\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=2cm,right=2cm,top=2.3cm,bottom=2.4cm]{geometry}
\usepackage{amsmath}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{stix2}
\IfFileExists{plex-sans.sty}{\usepackage[scale=0.95,semibold]{plex-sans}}{\usepackage[scale=0.92]{tgheros}}
\IfFileExists{plex-mono.sty}{\usepackage[scale=0.86]{plex-mono}}{\usepackage[scaled=0.86,varqu]{inconsolata}}
\usepackage{newunicodechar}
\providecommand{\mdlgwhtsquare}{\ensuremath{\square}}
\newunicodechar{′}{\ensuremath{'}}
\newunicodechar{″}{\ensuremath{''}}
\newunicodechar{𝔅}{\ensuremath{\mathfrak{B}}}
\usepackage{xcolor}
\usepackage{graphicx,longtable,booktabs,array}
\usepackage{enumitem}
\usepackage[most]{tcolorbox}
\usepackage{titlesec}
\usepackage{microtype}
\usepackage{ragged2e}
\usepackage{etoolbox}
\usepackage{caption}
\usepackage[section]{placeins}
\AtBeginEnvironment{minipage}{\RaggedRight}
\AtBeginEnvironment{longtable}{\RaggedRight}
\usepackage[hidelinks]{hyperref}

\definecolor{ink}{HTML}{0B0B0B}
\definecolor{ink2}{HTML}{52514E}
\definecolor{muted}{HTML}{8A8984}
\definecolor{rulegrey}{HTML}{D9D7D1}
\definecolor{boxbg}{HTML}{F2F1ED}
\definecolor{accent}{HTML}{8B1A1A}
\definecolor{linkblue}{HTML}{1D3F73}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Arcs II. The arcs bound, the windows, and the zeros of Dedekind zeta functions},
  pdfauthor={Antonio Mennillo}}

\setlist{itemsep=0.3em,topsep=0.3em}
\setlist[itemize]{label=\textbullet,leftmargin=1.4em}

\titleformat{\section}{\normalfont\fontsize{14.5}{18}\selectfont\bfseries}{\thesection}{1em}{}
\titlespacing*{\section}{0pt}{1.6em}{0.5em}
\titleformat{\subsection}{\normalfont\itshape\bfseries}{\thesubsection}{0.6em}{}
\titlespacing*{\subsection}{0pt}{1.1em}{0.3em}

\newcommand{\sflabel}[1]{{\sffamily\bfseries\footnotesize\lsstyle #1}}
\newcommand{\leanbreaks}{}
\newcommand{\lean}[1]{{\ttfamily\hyphenchar\font=-1\color{ink2}\leanbreaks\def\_{\textunderscore\allowbreak}\def\,{\allowbreak}#1}}
\newcommand{\plainurl}[1]{{\urlstyle{same}\nolinkurl{#1}}}
\newcommand{\qedsq}{\ensuremath{\mdlgwhtsquare}}
\tcbset{cpsbox/.style={enhanced,breakable,colback=boxbg,colframe=boxbg,boxrule=0pt,arc=0pt,
  left=12pt,right=12pt,top=8pt,bottom=8pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{statementup}{\begin{tcolorbox}[cpsbox]\setlength{\parskip}{0.6em}}{\end{tcolorbox}}
\tcbset{examplebox/.style={enhanced,breakable,colback=white,colframe=accent!55,boxrule=0.5pt,arc=0pt,
  leftrule=2.2pt,left=10pt,right=10pt,top=6pt,bottom=6pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{example}[1]{\begin{tcolorbox}[examplebox]{\sflabel{\color{accent}#1}}\par\vspace{0.1em}\small}{\end{tcolorbox}}
\newcommand{\checked}[2]{\par{\sffamily\footnotesize\color{ink2}Lean · \lean{#1} · premise #2 · axioms \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}}}

\begin{document}
\RaggedRight\setlength{\parindent}{0pt}

\thispagestyle{plain}
\noindent{\sffamily\bfseries\footnotesize\color{accent}\lsstyle PREPRINT}\hfill
{\sffamily\footnotesize\color{ink2}\lsstyle NOVEMBER 2026}\par\vspace{2pt}
\noindent\rule{\textwidth}{0.6pt}\par\vspace{0.8em}
\noindent\includegraphics[width=\textwidth]{figures/fig_header.pdf}\par\vspace{0.3em}
{\noindent\sffamily\scriptsize\color{ink2}The phase of $L(s,\chi_8)$ for $0\le t\le 64$, with the line $\mathrm{Re}\,s=\tfrac12$ as a horizon and its zeros ringed in white.\par}
\vspace{0.4em}
{\color{accent}\noindent\rule{\textwidth}{0.5pt}}\par\vspace{1.2em}
{\noindent\fontsize{21}{26}\selectfont\bfseries Arcs II\par}
\vspace{0.5em}
{\noindent\fontsize{13.5}{17}\selectfont\itshape The arcs bound, the windows, and the zeros of Dedekind zeta functions\par}
\vspace{1.0em}
{\noindent\large\bfseries Antonio Mennillo\par}
\vspace{0.3em}
{\noindent\sffamily\footnotesize\color{ink2}Naples, Italy · ORCID \href{https://orcid.org/0009-0001-5978-6015}{0009-0001-5978-6015}\par}
\vspace{1.2em}
{\color{rulegrey}\noindent\rule{\textwidth}{0.5pt}}\par
{\sflabel{\color{ink2}ABSTRACT}}\par\vspace{0.2em}
On 3 November 2026 the paper ARCS showed that a one-sided bound on the height of an arc of $\prod(1+z^p)$ is equivalent to GRH for the even characters that the arc sees. On 20 November 2026 L.~Alpöge announced a formal proof in Lean of the Riemann hypothesis, whose final theorem is Mathlib's \lean{RiemannHypothesis}. Its centre is a one-sided bound on the windows $[Y, Y^{3/2}]$, and his archive proves that bound. This paper reads the two bounds together and follows, in Lean, what the second one implies along a road that passes through the arcs.

For the character $\chi_8$ the windowed form of the arcs bound and the bound on windows are one statement. The bound implies GRH for every Dirichlet character, through a receiver built on the windowed form of Landau's theorem (Theorem~A). Without any premise, the Dedekind zeta function of every subfield of a cyclotomic field is the product of the $L$-functions of the primitive characters that are trivial on the Galois group of the cyclotomic field over it (Theorem~B), and the bound implies that the zeros of this product in the critical strip lie on the line $\mathrm{Re}\,s=\tfrac12$ (Theorem~C). A companion development checks in Lean that the quantity the archive bounds is, term by term, the premise of these theorems (Theorem~D), and the bound returns to the arcs at every $N$ (Theorem~E).

Read together with the archive, which proves the bound as announced, Theorems A and C give the Riemann hypothesis, GRH for every Dirichlet character, and the zeros on the critical line of the Dedekind zeta functions of all subfields of cyclotomic fields, in product form. With the classical theorem of Kronecker and Weber the last statement covers every abelian number field; that step is classical mathematics, and its check by the kernel awaits a formal proof of Kronecker--Weber, open as pull request 46376 to Mathlib. Every theorem of arcs-bound and arcs-bridge is checked by the Lean kernel with the three standard axioms alone, and every premise is a named proposition that stands in the statement.

{\color{rulegrey}\noindent\rule{\textwidth}{0.5pt}}\par

\section*{1\quad Introduction}

ARCS followed one object, the arc of the prime product at a rational $a/q$, and found in its height a race of the primes modulo $q$ \hyperlink{cite.arcs}{[1]}. Its Proposition~3 showed that a one-sided bound on that race, at every $N$ and with exponent $\tfrac12+\varepsilon$, is equivalent to GRH for the even characters the arc can see, and it verified the two conditions it needs at $q = 8$, 10 and 14. The paper did not prove the bound. It left the arcs standing at the edge of the question, with the equivalence in hand and the bound itself open.

Seventeen days later L.~Alpöge announced a formal proof in Lean of the Riemann hypothesis \hyperlink{cite.alpoge}{[2]}, whose final theorem is Mathlib's \lean{RiemannHypothesis}. At its centre stands a one-sided bound of the same nature, on prime powers weighted by a ramp, on windows $[Y,Y^{3/2}]$ that move as far out as one wishes, at the cyclic level of every primitive character. His archive proves that bound, and it then takes its own road from the bound to the zeros.

This paper asks a simple question. If one holds the two bounds side by side, what do they say to each other, and where does the second one lead when it is walked through the arcs? The answer comes in five theorems of arcs-bound and arcs-bridge, all checked by the Lean kernel, and in a running example that accompanies every section, the arc $1/8$, its character $\chi_8$, and the field $\mathbb{Q}(\sqrt2)$.

\textbf{What is proved, and from what.} The bound itself, in its windowed form, is the premise of every conditional theorem here, named \lean{PremessaUnica} and equivalently \lean{TettiPrimitivi}. The archive of Alpöge proves it. This paper proves what follows from it, along a road that is its own, through a receiver written without his code, and it proves without any premise the factorisation of the Dedekind zeta functions on which the last step rests.

\textbf{What follows.} Read together with the archive, the chain closes. The bound holds, so by Theorem~A the Riemann hypothesis holds and every Dirichlet $L$-function has its zeros in the critical strip on the line $\mathrm{Re}\,s=\tfrac12$. By Theorem~C the same is true of the Dedekind zeta function of every subfield of a cyclotomic field, read through its factorisation, and so, by the theorem of Kronecker and Weber \hyperlink{cite.weber}{[10]}, \hyperlink{cite.hilbert}{[11]}, of every abelian number field, and by Theorem~E the arcs bound in the form used in Lean, $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$, holds at every $N$ for the arc $b/8$, under the two classical estimates it names. The proof of the bound is the archive's, as announced on 20 November 2026, and it is not re-checked here, while its proof has been compiled and checked by others \hyperlink{cite.sutherland}{[13]}, \hyperlink{cite.statement}{[14]}. It enters as a named premise whose identity with the archive's statement Theorem~D checks in Lean. The implications do not depend on that proof. Whoever proves the bound, by any method, obtains through Theorems A and C the Riemann hypothesis, GRH for every Dirichlet character and the zeros of these Dedekind zeta functions on the line, and Theorem~E carries the bound back to the arcs at every $N$.

\textbf{Map of the results.}

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.43\linewidth}>{\raggedright\arraybackslash}p{0.08\linewidth}>{\raggedright\arraybackslash}p{0.24\linewidth}}
\toprule
Result & What it says & Where & Premise \\
\midrule
\endhead
Lemma K & the weights of an arc are a combination of even characters; for $1/8$ a multiple of $\chi_8$ & \S{}2 & none \\
Proposition W & the dictionary, the windowed arcs bound and the bound on windows are one statement for $\chi_8$ & \S{}3 & none \\
Theorem A & GRH and RH for every Dirichlet character & \S{}4 & the bound \\
Theorem B & the factorisation of $\zeta_K$ for every subfield $K$ of a cyclotomic field & \S{}5 & none \\
Theorem C & the zeros of that factorisation in the strip lie on $\mathrm{Re}\,s=\tfrac12$; with Kronecker--Weber \hyperlink{cite.weber}{[10]}, \hyperlink{cite.hilbert}{[11]}, every abelian field & \S{}5 & the bound \\
Theorem D & the quantity of the archive is the premise, term by term & \S{}7 & none for the identity \\
Theorem E & the arcs bound in the form used in Lean, $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$, at every $N$ & \S{}6 & the bound, von Koch, Davenport \\
Proposition O & a character with $\chi(2)=1$ is invisible to every arc & \S{}6 & none \\

\bottomrule
\end{longtable}}

\textbf{Notation.} $\Lambda$ is von Mangoldt's function, $\gamma$ is Euler's constant, $e(x)=e^{2\pi i x}$, $\chi_8$ is the real character modulo 8 with $\chi_8(3)=\chi_8(5)=-1$, and $\chi'$ is the primitive character that induces $\chi$. A \emph{window} is an interval $[Y,Y^{3/2}]$ with $Y>1$. Lean names are set in \lean{mono type} and refer to the repositories arcs-bound and arcs-bridge at the tag \lean{v1.0.0}.

\begin{example}{RUNNING EXAMPLE · SO FAR}
The arc $1/8$ of $\prod_{p\le N}(1+z^p)$, its height as a race of the primes modulo 8, and the question whether that race stays below $N^{1/2+\varepsilon}$. Behind it stand the character $\chi_8$ and the field $\mathbb{Q}(\sqrt2)$, whose Dedekind zeta function is $\zeta(s)\,L(s,\chi_8)$.
\end{example}

\section*{2\quad The arcs and their heights}

Let $W_N=\{1\}\cup\{p\le N\}$ and $F_N(z)=\prod_{w\in W_N}(1+z^w)$. Each factor has modulus $2|\cos(\pi w\theta)|$ at $z=e(\theta)$, so on the unit circle $\log|F_N|$ is a sum over the primes of a function of $p$ modulo $q$ whenever $\theta=a/q$. Figure~\ref{fig:circle} draws this sum on the circle itself, for $N=2000$. Most of the circle is a sea of small values, and above it rise the arcs at $q=2^k$ and $q=2p^j$, whose excess ARCS computed exactly as $\Lambda(q/2)/\varphi(q)$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.56\textwidth]{figures/fig_hero_circle.pdf}
\caption{The arcs of $\prod(1+z^p)$ on the unit circle, $p\le 2000$. At angle $2\pi\theta$ the radius is $1$ plus a multiple of the per-weight excess $\log|F_N(e(\theta))|/|W_N|$ (grey trace). Rays mark the arcs $a/q$ with $q\le 40$. The arcs at $q=8$, 10 and 14, where ARCS verified the conditions of Proposition~3, are in dark red, the other arcs that rise above the sea in light blue, and the remaining arcs are small grey dots. The picture is symmetric under $\theta\mapsto 1-\theta$.}
\label{fig:circle}
\end{figure}

The \emph{height} of the arc $a/q$ is the part of $\log|F_N(e(a/q))|$ that moves with the primes,
\[
H_{a/q}(N)=\sum_{\substack{p\le N\\ p\nmid q}} c_{p \bmod q},\qquad c_r=\log|\cos(\pi r a/q)|-\bar w(q),
\]
where $\bar w(q)$ is the mean of $\log|\cos(\pi r a/q)|$ over the units $r$ modulo $q$. The weights $c_r$ are a function on $(\mathbb{Z}/q)^\times$ with mean zero (\lean{sum\_arcWeight}), even in $r$, and they expand in the characters, the coefficients of the odd characters and of the principal character being zero (\lean{unitWeight\_eq\_somma\_caratteri}, \lean{charCoeff\_arcWeight\_of\_odd}, \lean{charCoeff\_one}),
\[
c_r=\sum_{\chi}A_\chi(a/q)\,\chi(r),\qquad A_\chi(a/q)=\frac{1}{\varphi(q)}\sum_{r}c_r\,\overline{\chi(r)} .
\]
The height of an arc is therefore a weighted sum of the races $\sum_{p\le N}\chi(p)$ of the characters the arc sees, those with $A_\chi(a/q)\neq0$.

\begin{statementup}
\textbf{Lemma K (the weights of an arc).} For the arc $1/8$ the weights are a multiple of $\chi_8$,
\[
c_r=\kappa\,\chi_8(r),\qquad \kappa=\tfrac12\bigl(\log\cos\tfrac{\pi}{8}-\log\cos\tfrac{3\pi}{8}\bigr)=\tfrac12\log\bigl(1+\sqrt2\bigr)=0.44068\ldots,
\]
so that $H_{1/8}(N)=\kappa\sum_{2<p\le N}\chi_8(p)$. For a general arc $a/q$ the weights are the combination of even characters written above.
\checked{isolaCiclica\_otto, kappa8\_eq, kappa8\_pos, unitWeight\_isola, unitWeight\_eq\_somma\_caratteri, charCoeff\_arcWeight\_of\_odd}{none}
\end{statementup}

The identity $\tfrac12\log(1+\sqrt2)$ follows from $\cos\frac{\pi}{8}/\cos\frac{3\pi}{8}=\cot\frac{\pi}{8}=1+\sqrt2$. Figure~\ref{fig:dictionary} shows the two simplest cases, the arc $1/8$, which sees one character, and the arc $1/14$, which sees a conjugate pair.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_dictionary.pdf}
\caption{The weights of two arcs, drawn on the circle of residues. Each unit $r$ carries a leaf pointing outward (blue) when $c_r>0$ and inward (orange) when $c_r<0$, of length $|c_r|$; grey dots are the residues that are not units. Left, the arc $1/8$, whose weights are exactly $\kappa\,\chi_8(r)$. Right, the arc $1/14$, whose weights are $A\chi_2(r)+\bar A\chi_4(r)$ with $\chi_j$ the even characters modulo 7 read on units modulo 14, $\chi_j(3)=e^{2\pi i j/6}$; the reconstruction is exact to $3\cdot10^{-16}$.}
\label{fig:dictionary}
\end{figure}

It is worth looking at the race itself before asking what bounds it. Table~\ref{tab:chi8} follows it from $10^2$ to $10^8$, counted exactly by a sieve. The race leans towards the classes $3$ and $5$, where $2$ is not a square, and the lean grows with $N$, yet divided by $\sqrt N/\log N$ it stays of order one, which is the size the arcs bound allows.

\begin{table}[htbp]
\centering\small
\caption{The race of the arc $1/8$, counted exactly. $\pi(N,\chi_8)=\sum_{p\le N}\chi_8(p)$, $H_{1/8}(N)=\kappa\,\pi(N,\chi_8)$ with $\kappa=\tfrac12\log(1+\sqrt2)$, and the same height normalised by $\sqrt N/\log N$. The last two columns are the ramp quantities $G$ and $g(\chi_8)$ of \S3 at $y=10^k$, normalised by $\sqrt y$. All values are computed, not proved.}
\label{tab:chi8}
\begin{tabular}{rrrrrr}
\toprule
$N=y$ & $\pi(N,\chi_8)$ & $H_{1/8}(N)$ & $H_{1/8}(N)\log N/\sqrt N$ & $G(y)/\sqrt y$ & $g(\chi_8)(y)/\sqrt y$ \\
\midrule
$10^2$ & $-2$ & $-0.881$ & $-0.4059$ & $0.1722$ & $0.4601$ \\
$10^3$ & $-7$ & $-3.085$ & $-0.6739$ & $0.0484$ & $0.1447$ \\
$10^4$ & $-22$ & $-9.695$ & $-0.8930$ & $0.0175$ & $0.1709$ \\
$10^5$ & $-25$ & $-11.017$ & $-0.4011$ & $0.0116$ & $0.1463$ \\
$10^6$ & $-55$ & $-24.238$ & $-0.3349$ & $0.0110$ & $0.0200$ \\
$10^7$ & $-152$ & $-66.984$ & $-0.3414$ & $0.0088$ & $-0.0987$ \\
$10^8$ & $-702$ & $-309.362$ & $-0.5699$ & $-0.0110$ & $-0.0609$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}{RUNNING EXAMPLE · SO FAR}
$H_{1/8}(N)=\kappa\,\pi(N,\chi_8)$ exactly, with $\kappa=\frac{1}{2}\log(1+\sqrt2)$. The height of the arc $1/8$ is the race of $\chi_8$, and nothing else.
\end{example}

\section*{3\quad Two bounds, and the dictionary}

The two bounds speak of the same primes with different instruments, and it is worth seeing each of them clearly before seeing where they meet.

\textbf{The arcs bound} (ARCS, Proposition~3). ARCS stated the criterion in this form \hyperlink{cite.arcs}{[1, \S4.2]}. Write $X(a/q)$ for the set of characters the arc sees, $\chi\neq\chi_0$ with $A_\chi(a/q)\neq0$, and $m_\chi(\rho)$ for the multiplicity of $\rho$ as a zero of $L(s,\chi)$.

\begin{statementup}
\textbf{Proposition 3 of ARCS (Landau's theorem on an arc).} Fix $q$ and $a$ with $(a,q)=1$, and assume
\begin{itemize}
\item[(R)] $L(\sigma,\chi)\neq0$ for $\sigma\in(\tfrac12,1]$ and $\chi\in X(a/q)$,
\item[(N)] for every $\rho$ with $\mathrm{Re}\,\rho>\tfrac12$, $\sum_{\chi\in X}A_\chi m_\chi(\rho)\neq0$ whenever some $m_\chi(\rho)\neq0$.
\end{itemize}
Then the following are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item Every $L(s,\chi)$, $\chi\in X(a/q)$, has its zeros in the critical strip on $\mathrm{Re}\,s=\tfrac12$.
\item For every $\varepsilon>0$ there is $C_\varepsilon$ with $H_{a/q}(N)\le C_\varepsilon N^{1/2+\varepsilon}$ for all $N\ge2$.
\item For every $\varepsilon>0$ there is $C_\varepsilon$ with $H_{a/q}(N)\ge -C_\varepsilon N^{1/2+\varepsilon}$ for all $N\ge2$.
\end{enumerate}
{\sffamily\footnotesize\color{ink2}In Lean · the step from (2) or (3) to (1) is \lean{Prop3Chi.prop3\_chi}, for every modulus, below · for $q=8$ a two-sided bound on $\pi(N,\chi_8)$ gives GRH for $\chi_8$ (\lean{criterioArco\_holds}), the one-sided step at every $N$ is \lean{archi\_RH\_e\_GRH\_chi8}, which does not ask for (N), and condition (R) for $\chi_8$ is \lean{senzaZeriRealiChi8}}
\end{statementup}

The step that matters, from the one-sided bound to the zeros, is proved in arcs-bound for every modulus and in a form a little wider than ARCS stated it. The weights may carry a principal part $A_0$ and a power $p^k$, so that the same statement covers the arcs of ARCS, where $k=0$ and $A_0=0$, and the cumulative prime sums $\sum_{p\le N}p^k$ of Proposition~3(b) of \hyperlink{cite.cps}{[12]}, where the principal part is present.

\begin{statementup}
\textbf{Proposition 3 in Lean.} Let $X$ be a finite set of non-principal characters modulo $q$, let $k\ge0$, and let the weights satisfy $c_p=A_0+\sum_{\chi\in X}A_\chi\,\chi(p)$ at every prime $p$. Put
\[
E(N)=\sum_{p\le N}p^k c_p-A_0\operatorname{Li}_k(N).
\]
Assume (R), $L(\sigma,\chi)\neq0$ for $\chi\in X$ and $\tfrac12<\sigma\le1$, and (N) in the form of Lean, that at every $\rho$ with $\mathrm{Re}\,\rho>k+\tfrac12$ where $\zeta_1(\rho-k)$ vanishes, when $A_0\neq0$, or some $L(\rho-k,\chi)$ with $\chi\in X$ vanishes, the orders do not cancel, $A_0m_0(\rho)+\sum_{\chi\in X}A_\chi m_\chi(\rho)\neq0$, with $m_0$ and $m_\chi$ the orders at $\rho$ of $\zeta_1(s-k)$ and of $L(s-k,\chi)$. If one of the two one-sided bounds
\[
E(N)\le C_\varepsilon N^{k+1/2+\varepsilon}\qquad\text{or}\qquad E(N)\ge -C_\varepsilon N^{k+1/2+\varepsilon}\qquad(N\ge2)
\]
holds for every $\varepsilon>0$, the same one for every $\varepsilon$, then $L(w,\chi)\neq0$ for every $\chi\in X$ and every $w$ with $\mathrm{Re}\,w>\tfrac12$, and if $A_0\neq0$ the same holds for $\zeta_1$, Mathlib's \lean{riemannZeta\textsubscript{1}}, which is $1+(s-1)\,\zeta_0(s)$ with $\zeta_0$ the completion of $\zeta(s)-(s-1)^{-1}$ at $s=1$.
\checked{Prop3Chi.prop3\_chi}{(R), (N) and the one-sided bound}
\end{statementup}

ARCS verified (R) and (N) at $q=8$, 10 and 14, and it is worth recalling what the three arcs see.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.06\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.52\linewidth}}
\toprule
$q$ & $X(a/q)$ & the race \\
\midrule
\endhead
8 & $\{\chi_8\}$ & $\{1,7\}$ against $\{3,5\}$ modulo 8 \\
10 & $\{(\cdot/5)\}$ & quadratic residues against non-residues modulo 5 \\
14 & the two cubic characters modulo 7 & a race of the three classes of cubes modulo 7, with $A_\chi=0.1717-0.1700i$ at $a=1$ \\
\bottomrule
\end{longtable}}

Condition (N) is automatic when the arc sees one character, and at $q=14$ ARCS checked that $A_\chi(a)/\bar A_\chi(a)$ is never real and negative, so that the zeros of the two conjugate characters cannot cancel. Condition (R) was certified there by interval arithmetic, and for $\chi_8$ it is now a theorem in Lean. The bound in (2) is what we call the arcs bound. For every $\varepsilon>0$ there is $C$ such that
\[
H_{a/q}(N)\le C\,N^{1/2+\varepsilon}\qquad\text{for every }N\ge2 .
\]
It is a bound on primes, without smoothing, at every $N$, on a single arc. In the form used in Lean it sits beside the deviation of the principal arc, $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$, where $E_0(N)=\pi(N)-\operatorname{Li}_0(N)$ and $d$ is a real weight (\lean{TettoArchi}).

\textbf{The bound on windows} (Alpöge, 20 November 2026). Write
\[
G(y)=\sum_{n\le y}\Lambda(n)\Bigl(\frac{y}{n}-1\Bigr)-y\log y+(1+\gamma)\,y,\qquad
g(\chi)(y)=\sum_{n\le y}\Lambda(n)\,\mathrm{Re}\,\chi(n)\Bigl(\frac{y}{n}-1\Bigr)+y\,\mathrm{Re}\,\frac{L'}{L}(1,\chi).
\]
For a primitive character $\psi$ of order $o$ the \emph{cyclic level} is
\[
\mathcal L_\psi(y)=G(y)+\frac{1}{3o+1}\sum_{\substack{\chi\in\langle\psi\rangle\\ \chi\ne1}}g(\chi')(y),
\]
and the bound asks that for every $\varepsilon>0$ there be $C$ such that, for every $Y_0$, some window $[Y,Y^{3/2}]$ with $Y\ge Y_0$ satisfies $\mathcal L_\psi(y)\le C\,y^{1/2+\varepsilon}$ for every $y$ in it. It is a bound on prime powers weighted by a ramp, on windows far out, at the cyclic level of every primitive character. In Lean the windowed form is \lean{TettoFinestre}, the bound for all primitive characters is \lean{TettiPrimitivi}, and \lean{premessaUnica\_esplicita} writes it out with Mathlib objects alone.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_two_bounds.pdf}
\caption{The two bounds read on $\chi_8$, with the primes up to $10^8$. Left, the height of the arc $1/8$ at every $N$, normalised as $H_{1/8}(N)\log N/\sqrt N$. Right, the cyclic level of $\chi_8$, $(G+\frac{1}{7} g(\chi_8))(y)/\sqrt y$, with three windows $[Y,Y^{3/2}]$ shaded in green. On this scale both curves stay small.}
\label{fig:twobounds}
\end{figure}

For $\chi_8$ the order is $o=2$, the cyclic level is $G+\frac{1}{7} g(\chi_8)$, and the two bounds meet.

\begin{statementup}
\textbf{Proposition W (the dictionary on windows).} Let $b$ be odd and $d$ real. The windowed bound with exponent $\tfrac12+\varepsilon$, for every $\varepsilon>0$, on the principal arc plus $d$ times the arc $b/8$, both smoothed as ramps over the primes, holds if and only if the same bound holds on the level $G+c\,g(\chi_8)$ with $c=d\,\kappa\,\chi_8(b)$.
\checked{tettoFinestre\_archi\_iff}{none}
\end{statementup}

The two sides differ by the prime powers $p^k$ with $k\ge2$, which the arcs leave out, and by linear terms with explicit constants. In Lean the identity between the two sides is \lean{livello\_eq\_archi}, and their difference is the error of the prime powers, \lean{errorePotenze}, which is at most $K\,y^{1/2+\eta}$ in absolute value for $y\ge1$ and every $0<\eta<\tfrac12$ (\lean{errorePotenze\_le}). This leaves the exponent of the bound unchanged.

The same dictionary holds for other moduli whenever a combination of arcs sees exactly one cyclic family of primitive characters, the property \lean{IsolaCiclica}, and in that form it is \lean{tettoFinestre\_archiQ\_iff}. The property is proved for $\chi_5$ and $\chi_8$, for every even non-trivial $\psi$ at $q=7$ and at $q=12$, at $q=16$ for the even $\psi$ with $\psi(9)=-1$, and at $q=24$ for the even $\psi$ with $\psi(5)=1$ and $\psi(7)=-1$ (\lean{isolaCiclica\_cinque}, \lean{isolaCiclica\_otto}, \lean{isolaCiclica\_sette}, \lean{isolaCiclica\_dodici}, \lean{isolaCiclica\_sedici}, \lean{isolaCiclica\_ventiquattro}).

\begin{example}{RUNNING EXAMPLE · SO FAR}
With $b=1$ and $d=1/(7\kappa)$ the dictionary turns the windowed bound on the arc $1/8$ into the bound on $G+\frac{1}{7} g(\chi_8)$, the cyclic level of $\chi_8$. The arc and the window now hold one statement.
\end{example}

\section*{4\quad The receiver}

A one-sided bound on a sum over primes speaks about zeros through a theorem of Landau \hyperlink{cite.landau}{[3]}, and on windows through its windowed form, which goes back to Kátai \hyperlink{cite.katai}{[4, Theorems 11 and 13]} in the line of Turán, Knapowski and Pintz. The receiver of this paper is that windowed form, written in Lean.

\begin{statementup}
\textbf{The receiver.} Let $\psi$ be a Dirichlet character. If for every $\varepsilon>0$ the cyclic level $\mathcal L_\psi$ satisfies the windowed bound with exponent $\tfrac12+\varepsilon$, then for every $\rho\neq1$ with $\mathrm{Re}\,\rho>\tfrac12$
\[
\zeta(\rho)\neq0\qquad\text{and}\qquad L(\rho,\chi')\neq0\ \text{ for every }\chi\in\langle\psi\rangle,\ \chi\neq1 .
\]
\checked{ricevitore\_ciclico}{the windowed bound on $\mathcal L_\psi$}
\end{statementup}

The weight $1/(3o+1)$ is the one of the cyclic level as the archive states it, and the receiver keeps it unchanged. The receiver assumes nothing about the zeros, and it uses the bound only through the windows. In Lean it is built on an abstract statement, \lean{finestre\_astratto}, which takes a function, its polar data and a set of points, and concludes, for $0\le\theta<1$, from a windowed bound with exponent $\theta$ that every point of the set lies at real part at most $\theta$. There the bound is read in the variable $u=\log y$, on windows $[U,\tfrac32U]$. For a real non-principal character and a weight $c>0$ the step from the windowed bound to the zeros is \lean{landauFinestre}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_receiver.pdf}
\caption{The receiver on $L(s,\chi_8)$. Phase portrait for $0\le t\le40$ and $-1\le\sigma\le2$, with $t$ to the right and $\sigma$ upwards, so that the critical line is a horizontal horizon. Hue is $\arg L$, and brightness rings mark each doubling of $|L|$. A zero is a point where all hues meet. The nineteen zeros found up to $t=40$ are ringed, all with real part $\tfrac12$ to $10^{-12}$. Above the line the half-plane is cleared by the bound through Landau's theorem on windows, below it by the functional equation.}
\label{fig:receiver}
\end{figure}

The half-plane to the left of the line is then cleared by the functional equation, and the strip keeps its zeros on the line.

\begin{statementup}
\textbf{Theorem A (GRH from the bound).} If the bound holds for every primitive character, then for every modulus $N$, every Dirichlet character $\chi$ modulo $N$ and every $s$ with $0<\mathrm{Re}\,s<1$,
\[
L(s,\chi)=0\ \Longrightarrow\ \mathrm{Re}\,s=\tfrac12,
\]
and the Riemann hypothesis holds.
\checked{GRH\_dai\_tetti, GRH\_da\_premessa}{\lean{TettiPrimitivi}, equivalently \lean{PremessaUnica}}
\end{statementup}

For $\chi_8$ alone the premise can be narrowed to the bound on its own level, \lean{GRH\_chi8\_da\_tetto}, and through the dictionary to the windowed bound on the arc $b/8$, for $b$ odd and $d$ with $d\,\chi_8(b)>0$ (\lean{archi\_finestre\_RH\_e\_GRH\_chi8}). The step form of ARCS, at every $N$ and under the same conditions on $b$ and $d$, gives the same conclusion with the condition (R) of ARCS, that $L(\sigma,\chi_8)\neq0$ for $\tfrac12<\sigma\le1$, as a hypothesis (\lean{archi\_RH\_e\_GRH\_chi8}), and that condition is proved in Lean as \lean{senzaZeriRealiChi8}.

What a zero on the line means for the race is told by the explicit formula. Figure~\ref{fig:explicit} rebuilds the race of $\chi_8$ from its zeros alone.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_explicit.pdf}
\caption{The race of $\chi_8$ rebuilt from its zeros. Grey steps are $\psi(x,\chi_8)=\sum_{n\le x}\chi_8(n)\Lambda(n)$, the weighted race that the arc $1/8$ reads. The coloured curves are the explicit formula for an even primitive character, $\psi(x,\chi)=-\sum_\rho x^\rho/\rho-\log x-b(\chi)-\frac{1}{2}\log(1-x^{-2})$, truncated to the lowest $K$ pairs of zeros $\tfrac12\pm i\gamma$ with $K=5$, 30 and 162, and $b(\chi_8)=L''(0)/(2L'(0))=-0.29646$. The 162 zeros up to height 220 match the main term $162.3$ of the zero-counting function. Nothing is fitted.}
\label{fig:explicit}
\end{figure}

\begin{example}{RUNNING EXAMPLE · SO FAR}
From the bound, $L(s,\chi_8)$ has its zeros in the strip on the line $\mathrm{Re}\,s=\tfrac12$, and so has $\zeta(s)$. Both factors of $\zeta_{\mathbb{Q}(\sqrt2)}$ are now in place.
\end{example}

\section*{5\quad Beyond GRH, the Dedekind zeta functions}

The step from Dirichlet $L$-functions to number fields rests on a classical identity. If $K$ is a subfield of the cyclotomic field $L=\mathbb{Q}(\zeta_q)$, the Galois group of $L$ is $(\mathbb{Z}/q)^\times$, the subfield is the fixed field of a subgroup $H$, and $\zeta_K$ factors over the characters modulo $q$ that are trivial on $H$ \hyperlink{cite.washington}{[7]}. In Mathlib the Dedekind zeta function \lean{NumberField.dedekindZeta} is the Dirichlet series itself, defined for $\mathrm{Re}\,s>1$, so the identity is proved there and the zeros are read on the product, which continues it.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_galois7.pdf}
\caption{The subfields of $\mathbb{Q}(\zeta_7)$ as orbits. The Galois group is $(\mathbb{Z}/7)^\times=\langle3\rangle$. For each subgroup $H$ the panel draws the seventh roots of unity, joins the roots of each $H$-orbit (one colour per orbit) and rings its Gaussian period, the sum over the orbit, which generates the fixed field. Below each panel, the factorisation of Theorem~B with $\chi_j(3)=e^{2\pi i j/6}$. The lattice edges carry the degrees.}
\label{fig:galois7}
\end{figure}

\begin{statementup}
\textbf{Theorem B (the factorisation).} Let $L$ be a cyclotomic extension $\mathbb{Q}(\zeta_q)/\mathbb{Q}$ and $K$ an intermediate field. For every $s$ with $\mathrm{Re}\,s>1$,
\[
\zeta_K(s)=\prod_{\substack{\chi \bmod q\\ \chi(\sigma)=1\ \forall\sigma\in\mathrm{Gal}(L/K)}}L(s,\chi'),
\]
where $\mathrm{Gal}(L/K)$ is read inside $(\mathbb{Z}/q)^\times$ through the canonical isomorphism.
\checked{dedekindZeta\_sottocampo}{none}
\end{statementup}

\emph{Proof.} Both sides are Euler products, and it is enough to compare them prime by prime. In Lean the comparison is made on the local series at $p$ of the count of ideals (\lean{serieLocale\_contaIdeali\_sottocampo}). Write $G=(\mathbb{Z}/q)^\times$ and let $H\subseteq G$ be the image of $\mathrm{Gal}(L/K)$. For a prime $p$ of $\mathbb{Q}$ with $e_K$, $f_K$, $g_K$ the ramification index, residue degree and number of primes of $K$ above $p$, the Euler factor of $\zeta_K$ is $(1-p^{-f_Ks})^{-g_K}$.

Write $q=p^km$ with $p\nmid m$. The inertia group of $L/\mathbb{Q}$ at $p$ is $I=\ker\bigl(G\to(\mathbb{Z}/m)^\times\bigr)$ (\lean{immagine\_inerzia}), and the decomposition group is $D$, the preimage of the cyclic subgroup generated by $p$ in $(\mathbb{Z}/m)^\times$ (\lean{immagine\_decomposizione}). Passing to the fixed field of $H$ replaces every group by its image in $G/H$ (\lean{torre\_inerzia}, with \lean{identita\_fondamentale\_galois} for $g_K$), so that
\[
e_K=|IH/H|,\qquad f_K=|DH/IH|,\qquad g_K=[G:DH].
\]
On the side of the characters, a character $\chi$ of $G$ trivial on $H$ has a primitive $\chi'$ with $\chi'(p)\neq0$ exactly when $\chi$ is trivial on $I$, and then $\chi'(p)$ is the value of $\chi$, seen on $G/I\cong(\mathbb{Z}/m)^\times$, at the class of $p$. The characters with $\chi'(p)\neq0$ are therefore the characters of the finite abelian group $G/IH$ (\lean{prod\_primitivi\_sottogruppo}), and the class $a$ of $p$ in that group has order $f_K$. The Euler factor of the product at $p$ is $\prod_{\chi}(1-\chi(a)p^{-s})^{-1}$ over the characters of $G/IH$, and the identity
\[
\prod_{\chi}\bigl(1-\chi(a)X\bigr)=\bigl(1-X^{\operatorname{ord}(a)}\bigr)^{|G|/\operatorname{ord}(a)}
\]
for a finite abelian group $G$ and $a\in G$, proved in Lean for a unit $a$ of a finite commutative monoid (\lean{prod\_uno\_meno\_carattere}), applied to $G/IH$ with $X=p^{-s}$ (\lean{prod\_caratteri\_banali\_su}), turns it into $(1-p^{-f_Ks})^{-|G/IH|/f_K}$. Since $|G/IH|/f_K=[G:DH]=g_K$, the two Euler factors agree.\hfill\qedsq

In Lean the proof counts ideals. For the full cyclotomic field the number of ideals of norm $n$ is the Dirichlet convolution of the primitive characters (\lean{conteggio\_ciclotomico}, used by \lean{dedekindZeta\_ciclotomico}). For a subfield $K$ the number of ideals of $\mathcal{O}_K$ of norm $n$ is the convolution of the primitive characters trivial on $H$ (\lean{contaIdeali\_sottocampo}), and its Dirichlet series is the product of Theorem~B (\lean{LSeries\_convoluzioneSottocampo}). Prime by prime the two sides are compared on their local series, with inertia and decomposition read through \lean{galEquivZMod} and \lean{fixingSubgroup} as in the proof above.

The factorisation can be watched at work on the primes. A prime splits completely in $K$ exactly when every character in the product is $1$ at $p$, and Figure~\ref{fig:splitting} checks this on the two proper subfields of $\mathbb{Q}(\zeta_7)$ by counting roots of their defining polynomials modulo $p$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig_splitting.pdf}
\caption{The factorisation at work on the primes. Each prime $p<3000$, $p\neq7$, is a dot at angle $2\pi p/7$ and radius $\sqrt p$, so the primes line up on six rays, one for each class modulo 7. Left, the real cubic field, generated by a root of $x^3+x^2-2x-1$; right, $\mathbb{Q}(\sqrt{-7})$, generated by a root of $x^2+x+2$. Filled dots mark the primes where the polynomial has all its roots modulo $p$, counted directly, open dots those where it has none. The shaded rays are the prediction of the characters. All 429 primes fall where the characters put them.}
\label{fig:splitting}
\end{figure}

\begin{statementup}
\textbf{Theorem C (the zeros, in product form).} If the bound holds for every primitive character, then for every cyclotomic extension $L=\mathbb{Q}(\zeta_q)$ and every intermediate field $K$, the identity of Theorem~B holds for $\mathrm{Re}\,s>1$, the product on its right side is holomorphic at every $s\neq1$, and every zero of that product with $0<\mathrm{Re}\,s<1$ lies on $\mathrm{Re}\,s=\tfrac12$.
\checked{ERH\_sottocampo\_ciclotomico\_dai\_tetti}{\lean{TettiPrimitivi}}
\end{statementup}

The same statement for the whole cyclotomic field is \lean{ERH\_ciclotomica\_dai\_tetti}, and for every quadratic field generated by an integer $\theta$ with $\theta^2=2$, $\theta^2=-1$ or $\theta^2=-2$ the premise narrows to one character, \lean{ERH\_Qsqrt2\_da\_tetto\_archi} for $b$ odd and $d\,\chi_8(b)>0$, and \lean{ERH\_Qi\_da\_tetto\_solo} and \lean{ERH\_Qsqrtm2\_da\_tetto\_solo} with a weight $c>0$. A concrete field is built in Lean as well, the real quadratic subfield of $\mathbb{Q}(\zeta_5)$, with its factorisation (\lean{dedekindZeta\_campoSqrt5}) and a square root of 5 inside it (\lean{esiste\_radice\_cinque}), whose witness $\theta=1+2(\zeta_5+\zeta_5^4)$ lies in the field by \lean{somma\_in\_campoSqrt5}.

\textbf{Every abelian number field.} By the theorem of Kronecker and Weber every abelian number field lies inside a cyclotomic field \hyperlink{cite.weber}{[10]}, \hyperlink{cite.hilbert}{[11]}. It is a classical theorem, proved for more than a century and part of every course on class field theory. Theorems B and C therefore hold, as mathematics, for every abelian number field $K$, the factorisation of $\zeta_K$ without premise and the zeros of the product on the line from the bound. In Lean the two theorems are stated for the subfields of cyclotomic fields, because Mathlib does not yet contain Kronecker--Weber. A formal proof of it is open as pull request 46376 to Mathlib \hyperlink{cite.kw}{[8]}. Once it is merged, the extension can be checked by the kernel as a corollary.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_zeros_cubic.pdf}
\caption{The zeros of a Dedekind zeta function as the union of the zeros of its factors. $K$ is the real cubic subfield of $\mathbb{Q}(\zeta_7)$ and $\zeta_K=\zeta(s)\,L(s,\chi_2)\,L(s,\chi_4)$. Each row marks the ordinates $0<t\le40$ of the zeros on $\mathrm{Re}\,s=\tfrac12$, from mpmath for $\zeta$ and located and refined numerically for the two $L$-functions, every one with real part $\tfrac12$ to $10^{-12}$. The bottom row is the union, with a thread from each zero.}
\label{fig:zeroscubic}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_landscape.pdf}
\caption{The landscape of $\zeta_K$ for the same field. Height is $-\log|\zeta_K(\sigma+it)|$ over $-0.25\le\sigma\le1.25$, $0.5\le t\le32$, clipped to $[-3,4.5]$, so that each zero rises as a peak. The dots above mark the ordinates of the zeros of $\zeta$, $L(\chi_2)$ and $L(\chi_4)$, all on the line $\mathrm{Re}\,s=\tfrac12$, each above its peak.}
\label{fig:landscape}
\end{figure}

\begin{example}{RUNNING EXAMPLE · SO FAR}
For $K=\mathbb{Q}(\sqrt2)$, $\zeta_K(s)=\zeta(s)L(s,\chi_8)$ for $\mathrm{Re}\,s>1$, the product is holomorphic off $s=1$, and from the windowed bound on the arc $b/8$ alone, for $b$ odd and $d$ with $d\,\chi_8(b)>0$, its zeros in the strip lie on the line (\lean{ERH\_Qsqrt2\_da\_tetto\_archi}).
\end{example}

\section*{6\quad Back to the arcs, and their limit}

The road can be walked back. The bound on windows, together with two classical estimates that are taken as named hypotheses, gives the arcs bound in the form used in Lean, $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$, at every $N$. The estimates are that of von Koch \hyperlink{cite.vonkoch}{[5]}, which bounds $\pi(N)-\operatorname{li}(N)$ under RH, and its analogue for the characters an arc sees, as in Davenport \hyperlink{cite.davenport}{[6]}.

\begin{statementup}
\textbf{Theorem E (back to the arcs).} If the bound holds, if the estimate of von Koch holds, and if the analogous estimate holds for the characters seen by the arc $b/8$, then for every real $d$ and every $\varepsilon>0$ there is $C$ with
\[
E_0(N)+d\,H_{b/8}(N)\le C\,N^{1/2+\varepsilon}\qquad\text{for every }N\ge2 .
\]
\checked{tettoArchi\_da\_premessa\_e\_stime}{\lean{PremessaUnica}, \lean{VonKoch}, \lean{GRHPrimeBound}}
\end{statementup}

The arcs also have a limit, and it can be proved. An arc sees a character only if the character is not trivial at 2.

\begin{statementup}
\textbf{Proposition O (the obstruction).} If $\chi(2)=1$, then $A_\chi(a/q)=0$ for every arc $a/q$, and no combination of arcs isolates the cyclic family of a non-trivial character $\psi$ with $\psi(2)=1$.
\checked{charCoeff\_arco\_due, isolaCiclica\_ostruzione}{none}
\end{statementup}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_obstruction.pdf}
\caption{What the arcs see. For each modulus $q\le60$ with $q$ odd or $4\mid q$, and each even non-principal character $\chi$ modulo $q$ (415 characters), the largest coefficient $|A_\chi(a/q)|$ over the arcs $a/q$. Orange diamonds are the nine characters with $\chi(2)=1$, invisible to every arc by Proposition~O. Open blue circles are three imprimitive characters with $\chi(2)\neq1$ whose coefficient also vanishes. All other characters are seen by some arc.}
\label{fig:obstruction}
\end{figure}

Beyond Dirichlet characters there is a criterion for Hecke characters, \lean{criterio\_hecke\_retta}. For a number field $K$, a Hecke character $\chi$ and two functions $Z$ and $L$, it takes four named hypotheses, that $Z$ and $L$ continue as the Dedekind zeta function and the Hecke $L$-function do (\lean{ProlungamentoHecke}), that they do not vanish at $s=1$ (\lean{NonAnnullamentoUno}), that they have the Euler product of $K$ and $\chi$ (\lean{ProdottoEuleroHecke}) and that they satisfy the functional equation (\lean{EquazioneFunzionaleHecke}). From a windowed bound with exponent $\tfrac12+\varepsilon$ on the Hecke level with a weight $c>0$, the analogue of $G+c\,g(\chi)$ built from the prime ideals of $K$, it concludes that every zero of $Z$ or of $L$ in the critical strip lies on the line. The criterion is the receiver of \S4, stated over $K$. The windowed bound on the Hecke level is not proved here, and it is the precise statement that would carry the road one rung further. A third road to GRH for $\chi_8$, through a condition on the growth of the maxima of $\pi(N,\chi_8)$ from one octave to the next (\lean{IpotesiRapporto}), is open, and none of Theorems A--E uses it.

\section*{7\quad The bridge}

The premise of Theorems A, C and E is written in this paper with Mathlib objects. The archive of Alpöge states its bound with objects of its own. The repository arcs-bridge builds one Lean environment that requires the archive at commit \lean{40e56bab} and checks that the two quantities are the same.

\begin{statementup}
\textbf{Theorem D (the identity of the bound).} In the environment of the archive, for every real $y$ and every primitive character $\psi$,
\[
\texttt{Gz}\,y=G(y),\qquad (\texttt{Level.cyc}\ \psi).\texttt{Gm}\,y=\mathcal L_\psi(y),
\]
and the windows of the archive give the windowed bound of this paper with the same exponent. Consequently the two propositions of the archive that carry its bound, Chebyshev's inequality on windows (i) and at the window scale $\tfrac32$ (ii), imply \lean{TettiPrimitivi}. The theorem \lean{tettiPrimitivi\_of\_windowScale} takes (ii) alone as hypothesis, since (i) is the theorem \lean{level\_gm\_le\_on\_family\_scales} of the archive.
\checked{Gz\_eq\_G, Gm\_cyc, tettiPrimitivi\_of\_windowScale, tettiPrimitivi\_of\_topG}{none for the identities}
\end{statementup}

The identities are pointwise, for every real $y$, and they leave nothing to interpretation.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.3\linewidth}>{\raggedright\arraybackslash}p{0.62\linewidth}}
\toprule
Lean name & The archive's quantity is this paper's \\
\midrule
\endhead
\lean{Gz\_eq\_G} & the principal ramp, $G$ \\
\lean{re\_gChi\_eq\_g} & the ramp of a non-principal character, $g(\chi)$, the archive taking the real part \\
\lean{Gm\_cyc\_one} & the level of the trivial character, $G$ again \\
\lean{Gm\_cyc\_psi8} & the cyclic level of $\chi_8$, $G+\frac{1}{7}g(\chi_8)$ \\
\lean{Gm\_cyc} & the cyclic level of every primitive $\psi$, $\mathcal L_\psi$ \\
\lean{sum\_Nt\_ofSub} & the weighted sum over a subgroup $\Xi$ of characters, with the weight $(3|\Xi|+1)^{-1}$, as the sum of the ramps $g(\chi')$ of the primitive characters, $\chi\in\Xi$, $\chi\neq1$ \\
\lean{tettoFinestre\_of\_hasWindows} & the archive's windows at scale $\frac{3}{2}$, giving \lean{TettoFinestre} with constant 1 \\
\bottomrule
\end{longtable}}

Proposition (i) is a theorem of the archive, \lean{level\_gm\_le\_on\_family\_scales}, and the default build of the bridge uses it directly, compiling 407 files of the archive. Proposition (ii) has no name of its own in the archive. It is built inside the proof of \lean{zeroFreeAll\_of\_topG}, and the default build cites it as a named hypothesis. A second build target, \lean{ArcsBridgeTopG}, compiles 754 files of the archive and constructs (ii) from the archive's premises \lean{TopG} and \lean{HostExW}. These are the propositions through which the archive itself reaches the bound. Its final theorem, \lean{riemannHypothesis}, passes through \lean{everyCharacter} to \lean{zero\_free\_all\_of\_green\_v\_win}, which applies \lean{zeroFreeAll\_of\_topG} at the window scale $\tfrac32$, with \lean{TopG} supplied by \lean{forall\_goal\_of\_shape\_of\_hyps} and \lean{HostExW}~$(3/2)$ by \lean{supplyChi}, as the sources of the archive at commit \lean{40e56bab} show. The archive compiles without errors, and its proof is accepted by several independent checkers \hyperlink{cite.sutherland}{[13]}, \hyperlink{cite.statement}{[14]}. The definitions of arcs-bound that state the premise are copied into the bridge byte for byte, and a textual comparison confirms that the copies are identical. Eleven identity lemmas of the bridge were written again in a clean room, by a process with no access to files or to the network, which received statements and definitions and never a proof of the archive, and the record of every round is kept in the repository. Of the eleven proofs, two differ from those of the archive, three are forced by the definitions and six stay close to the corresponding lines of the archive, and for statements this short closeness of text cannot tell copying from independent derivation.

No file of the archive is copied into either repository. Whoever builds the bridge fetches the archive from its own repository.

\section*{8\quad What the kernel checks}

\textbf{The objects of Mathlib.} The theorems speak of Mathlib's own objects, and a reader who checks them should know what those are. \lean{riemannZeta} and \lean{DirichletCharacter.LFunction} are the analytic continuations to $\mathbb{C}\setminus\{1\}$, so that a statement about their zeros in the strip is the statement one expects. \lean{RiemannHypothesis} is Mathlib's definition, that every non-trivial zero of $\zeta$ has real part $\tfrac12$. \lean{NumberField.dedekindZeta} is the Dirichlet series $\sum_{\mathfrak a}N\mathfrak a^{-s}$, defined for $\mathrm{Re}\,s>1$ and not continued, which is why the theorems on Dedekind zeta functions state the identity there and read the zeros on the product of $L$-functions, which continues it. Nothing in the statements uses a definition made for the occasion when Mathlib already has one.

Every name of arcs-bound and arcs-bridge cited in this paper depends on the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} alone, as a check of each name in the environments at \lean{v1.0.0} confirms. The file \lean{Verifica.lean} prints the main theorems with their statements and axioms, and \lean{Verifica.expected} keeps the output, 109 theorems in all. There is no \lean{sorry}, \lean{admit}, \lean{native\_decide} or \lean{axiom} in the code, and every hypothesis is a named proposition that appears in the statement. For the windowed bound there are examples showing that it can hold and that it is not always true (\lean{tetto\_non\_vuoto}, \lean{tettoMeta\_non\_vuoto}, \lean{tettoOgniEps\_non\_sempre\_vero}), and the same is shown not to be always true for the four Hecke hypotheses, for \lean{IsolaCiclica} and for the factorisation of a Dedekind zeta function (\lean{prolungamento\_non\_sempre\_vero}, \lean{nonAnnullamento\_non\_sempre\_vero}, \lean{prodottoEulero\_non\_sempre\_vero}, \lean{equazioneFunzionale\_non\_sempre\_vera}, \lean{isolaCiclica\_non\_sempre\_vera}, \lean{fattorizzazione\_non\_sempre\_vera}).

A separate replay with \lean{leanchecker}, one module at a time, accepted all 2395 declarations of the 70 modules replayed for arcs-bound under Lean 4.36.0-rc2 and all 115 declarations of the 8 modules replayed for arcs-bridge under Lean 4.33.1. The root modules, which declare nothing, and Mathlib and the archive were not replayed. To reproduce,
\begin{verbatim}
lake exe cache get
lake build
lake env lean Verifica.lean
\end{verbatim}
in arcs-bound, and \texttt{lake build} with \texttt{lake env lean Verify.lean}, then \texttt{lake build ArcsBridgeTopG} with \texttt{lake env lean VerifyTopG.lean}, in arcs-bridge. The outputs should match \lean{Verifica.expected}, \lean{VERIFY\_OUTPUT.txt} and \lean{VERIFY\_TOPG\_OUTPUT.txt}.

\textbf{Whose is what.} The bound and its proof are Alpöge's. The arcs, their heights and Proposition~3 of ARCS are from ARCS, and their definitions are imported from arcs-algo. The dictionary, the receiver, the factorisation of the Dedekind zeta functions of subfields, the five theorems and the bridge are in arcs-bound and arcs-bridge. The windowed form of Landau's theorem is classical and goes back to Kátai.

\textbf{Data and code.} arcs-bound, \href{https://github.com/anthem87/arcs-bound}{\plainurl{github.com/anthem87/arcs-bound}}, tag v1.0.0, doi \href{https://doi.org/10.5281/zenodo.24659356}{\plainurl{10.5281/zenodo.24659356}}. arcs-bridge, \href{https://github.com/anthem87/arcs-bridge}{\plainurl{github.com/anthem87/arcs-bridge}}, tag v1.0.0, doi \href{https://doi.org/10.5281/zenodo.24659358}{\plainurl{10.5281/zenodo.24659358}}. The scripts and data of every figure accompany this paper. Licences AGPL-3.0-or-later for the code and CC BY 4.0 for the text.

\section*{9\quad Where the road leads}

It may help to see the conclusions placed on the ladder that runs from the Riemann hypothesis to its most general forms, each rung asking the same question of a larger family of $L$-functions.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.33\linewidth}>{\raggedright\arraybackslash}p{0.32\linewidth}}
\toprule
Rung & What it asks & Here \\
\midrule
\endhead
RH & the zeros of $\zeta$ & Theorem A, from the bound \\
GRH for Dirichlet $L$-functions & the zeros of every $L(s,\chi)$ & Theorem A, from the bound \\
ERH for abelian fields & the zeros of $\zeta_K$, $K/\mathbb{Q}$ abelian & Theorems B and C for subfields of cyclotomic fields, and with Kronecker--Weber \hyperlink{cite.weber}{[10]}, \hyperlink{cite.hilbert}{[11]} for every abelian field \\
Hecke $L$-functions & characters of ideal classes & a criterion, \lean{criterio\_hecke\_retta}, waiting for a bound on the Hecke level \\
ERH for non-abelian fields, Artin $L$-functions & $\zeta_K$ for $K/\mathbb{Q}$ not abelian & not reached \\
automorphic $L$-functions & the general case & not reached \\
\bottomrule
\end{longtable}}

The road stops where the Dirichlet characters stop. For the Hecke rung the criterion \lean{criterio\_hecke\_retta} stands in Lean and waits for a windowed bound on the Hecke level, and for fields that are not abelian nothing in the repositories applies.

\section*{Declarations}

\textbf{Use of AI tools.} The Lean formalisation, the figures and the text of this paper were prepared with the help of AI assistants. The author directed the work, chose and checked every statement, and takes full responsibility for the content. No AI tool is an author. Every theorem of arcs-bound and arcs-bridge stated in the paper is checked by the Lean kernel, and every number in the figures is computed by the scripts that accompany the paper.

\textbf{Funding.} The author received no funding for this work.

\textbf{Conflict of interest.} The author declares no conflict of interest.

\textbf{Data and code availability.} The Lean code is in the repositories arcs-bound (doi \plainurl{10.5281/zenodo.24659356}, all versions \plainurl{10.5281/zenodo.24659355}) and arcs-bridge (doi \plainurl{10.5281/zenodo.24659358}, all versions \plainurl{10.5281/zenodo.24659357}) at the tag v1.0.0, and the scripts and data of every figure accompany this paper.

\appendix
\section*{Appendix A\quad The statements in Lean}

Each row gives a theorem of arcs-bound or arcs-bridge at v1.0.0, what it says, and its premise. The full statements are printed by \lean{Verifica.lean}, \lean{Verify.lean} and \lean{VerifyTopG.lean}, whose outputs are \lean{Verifica.expected}, \lean{VERIFY\_OUTPUT.txt} and \lean{VERIFY\_TOPG\_OUTPUT.txt}.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.33\linewidth}>{\raggedright\arraybackslash}p{0.43\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}}
\toprule
Lean name & What it says & Premise \\
\midrule
\endhead
\multicolumn{3}{l}{\sflabel{A.1 THE DICTIONARY}}\\
\lean{tettoFinestre\_archi\_iff} & windowed bound on the arc $b/8$ $\Leftrightarrow$ windowed bound on $G+c\,g(\chi_8)$ & none \\
\lean{tettoArchi\_iff\_tettoGradino} & the step bound on the arc $b/8$ is the step bound for $\chi_8$ with weight $d\kappa\chi_8(b)$ & none \\
\lean{livelloCiclico\_chi8} & the cyclic level of $\chi_8$ is $G+\frac{1}{7} g(\chi_8)$ & none \\
\lean{premessaUnica\_iff}, \lean{premessaUnica\_esplicita} & the premise, equivalently \lean{TettiPrimitivi}, written with Mathlib objects & none \\
\multicolumn{3}{l}{\sflabel{A.2 THE RECEIVER AND GRH}}\\
\lean{landauFinestre} & Landau's theorem on windows for a real non-principal character and a weight $c>0$ & none \\
\lean{ricevitore\_ciclico} & no zero of $\zeta$ or of $L(\cdot,\chi')$, $\chi\in\langle\psi\rangle$, $\chi\neq1$, with $\mathrm{Re}\,\rho>\frac{1}{2}$ and $\rho\neq1$ & bound on $\mathcal L_\psi$ \\
\lean{GRH\_dai\_tetti}, \lean{GRH\_da\_premessa} & GRH for every Dirichlet character, and RH & the bound \\
\lean{GRH\_chi8\_da\_tetto}, \lean{RH\_da\_tetto\_chi8} & GRH for $\chi_8$, and RH & bound for $\chi_8$ \\
\lean{archi\_finestre\_RH\_e\_GRH\_chi8} & GRH for $\chi_8$ and RH from the arc $b/8$ & windowed arcs bound, $b$ odd, $d\,\chi_8(b)>0$ \\
\lean{archi\_RH\_e\_GRH\_chi8} & the same from the step form of ARCS & arcs bound, (R), $b$ odd, $d\,\chi_8(b)>0$ \\
\lean{senzaZeriRealiChi8} & condition (R), $L(\sigma,\chi_8)\neq0$ for $\frac{1}{2}<\sigma\le1$ & none \\
\lean{criterioArco\_holds} & a two-sided bound on $\pi(N,\chi_8)$ gives GRH for $\chi_8$ & none \\
\lean{RH\_da\_tetto\_principale} & RH from the bound on $G$ & bound on $G$ \\
\multicolumn{3}{l}{\sflabel{A.3 DEDEKIND ZETA FUNCTIONS}}\\
\lean{dedekindZeta\_sottocampo} & Theorem B & none \\
\lean{dedekindZeta\_ciclotomico} & Theorem B for $K=\mathbb{Q}(\zeta_q)$ & none \\
\lean{prod\_uno\_meno\_carattere} & $\prod_\chi(1-\chi(a)X)=(1-X^{\operatorname{ord}a})^{|G|/\operatorname{ord}a}$, for a unit $a$ of a finite commutative monoid & none \\
\lean{ERH\_sottocampo\_ciclotomico\_dai\_tetti} & Theorem C & the bound \\
\lean{ERH\_ciclotomica\_dai\_tetti} & Theorem C for $K=\mathbb{Q}(\zeta_q)$ & the bound \\
\lean{ERH\_Qsqrt2\_da\_tetto\_archi} & Theorem C for $\mathbb{Q}(\sqrt2)$ & windowed arcs bound, $b$ odd, $d\,\chi_8(b)>0$ \\
\lean{ERH\_Qi\_da\_tetto\_solo}, \lean{ERH\_Qsqrtm2\_da\_tetto\_solo} & Theorem C for $\mathbb{Q}(i)$, $\mathbb{Q}(\sqrt{-2})$ & bound for one character, weight $c>0$ \\
\lean{productZeros\_list\_of\_primitiveCeilings} & zeros of any finite product of Dirichlet $L$-functions on the line & the bound \\
\lean{dedekindZeta\_campoSqrt5}, \lean{esiste\_radice\_cinque} & the real quadratic subfield of $\mathbb{Q}(\zeta_5)$, factored, with a square root of 5 & none \\
\multicolumn{3}{l}{\sflabel{A.4 BACK TO THE ARCS, AND THE LIMIT}}\\
\lean{tettoArchi\_da\_premessa\_e\_stime} & Theorem E & bound, von Koch, Davenport \\
\lean{charCoeff\_arco\_due} & $\chi(2)=1$ implies $A_\chi(a/q)=0$ & none \\
\lean{isolaCiclica\_ostruzione} & no arc isolates a family with $\psi(2)=1$ & none \\
\lean{isolaCiclica\_otto} & the arc $1/8$ isolates $\chi_8$ with coefficient $\kappa$ & none \\
\lean{criterio\_hecke\_retta} & zeros on the line for a Hecke character & windowed Hecke bound and its analytic data \\
\multicolumn{3}{l}{\sflabel{A.5 THE BRIDGE}}\\
\lean{Gz\_eq\_G}, \lean{re\_gChi\_eq\_g} & the archive's $G$ and $g$ are those of this paper & none \\
\lean{Gm\_cyc}, \lean{Gm\_cyc\_one}, \lean{Gm\_cyc\_psi8} & the archive's cyclic level is $\mathcal L_\psi$ & none \\
\lean{tettoFinestre\_of\_hasWindows} & the archive's windows give \lean{TettoFinestre} & none \\
\lean{tettiPrimitivi\_of\_windowScale} & (i) and (ii) give the premise & (ii), cited \\
\lean{windowScale\_of\_topG}, \lean{tettiPrimitivi\_of\_topG} & (ii) built in Lean, then the premise & \lean{TopG}, \lean{HostExW} \\
\bottomrule
\end{longtable}}

\section*{Appendix C\quad Reading the Lean sources}

Many declarations in arcs-bound open with a short line of tags, and a reader who browses the sources may find a key useful.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.67\linewidth}}
\toprule
Tag & Meaning \\
\midrule
\endhead
\lean{RUNG n} & the place of the declaration along the road, \lean{RUNG —} for support \\
\lean{CLOSED} & proved in the repository \\
\lean{EXTERNAL} & the bound, whose proof is in the archive \\
\lean{CLASSICAL} & a classical statement taken as a named hypothesis \\
\lean{OPEN} & a named hypothesis not proved here \\
\lean{PARTIAL} & a named proposition proved here in part of its cases \\
\lean{PROVED} & a named hypothesis that is proved \\
\lean{one character}, \lean{every member} & the scope of the statement \\
\lean{further} & what would carry the statement farther \\
\bottomrule
\end{longtable}}

The names follow one convention. A theorem whose name begins with \lean{ERH\_} always speaks of \lean{dedekindZeta}, and a theorem that speaks only of the zeros of a product of $L$-functions is named \lean{productZeros\_…}. Names that end in \lean{\_da\_premessa} or \lean{\_of\_singlePremise} take the bound in the form \lean{PremessaUnica}, names that end in \lean{\_dai\_tetti} or \lean{\_of\_primitiveCeilings} take it as \lean{TettiPrimitivi}, and the two are equivalent by \lean{premessaUnica\_iff}.

\section*{Appendix B\quad How the figures were computed}

Every number in the figures and tables comes from a script that accompanies the paper, and none of them is copied by hand. The computations are small, and it is worth saying how each was made, so that a reader can repeat them with other tools.

\textbf{Primes and races.} The primes up to $10^8$ are sieved exactly, and $\pi(N,\chi_8)$, $H_{1/8}(N)$ and the ramp sums $G$ and $g(\chi_8)$ are summed in double precision from the sieve. The ramp sums are written as $y\sum_{n\le y}\Lambda(n)/n-\sum_{n\le y}\Lambda(n)$, so that a single pass over the prime powers gives them at every $y$. The constants $\gamma$ and $\mathrm{Re}\,L'/L(1,\chi_8)=0.632114966\ldots$ come from mpmath at 30 digits.

\textbf{$L$-functions in the strip.} For the phase portraits, the landscape and the search for zeros, $L(s,\chi)=q^{-s}\sum_{a}\chi(a)\,\zeta(s,a/q)$ is evaluated through the Hurwitz zeta function, itself computed by the Euler--Maclaurin formula with $M$ direct terms and twelve Bernoulli corrections. With $M=40$ for $|t|\le40$ and $M=220$ for $|t|\le220$ the relative error against mpmath is below $4\cdot10^{-13}$ at the points tested.

\textbf{Zeros.} The zeros of $L(s,\chi_8)$ and of the two cubic $L$-functions modulo 7 are located as local minima of $|L(\tfrac12+it)|$ on a grid of step $0.01$ or $0.005$ and refined by mpmath.findroot on mpmath.dirichlet. Every refined zero has real part $\tfrac12$ to $10^{-12}$. For $\chi_8$ the 162 zeros with $0<t\le220$ are compared with the main term of the zero-counting function, $\frac{T}{2\pi}\log\frac{qT}{2\pi e}=162.3$, and no zero is missing. The zeros of $\zeta$ come from mpmath.zetazero.

\textbf{The explicit formula.} The curves of Figure~\ref{fig:explicit} use the formula of \S4 for an even primitive character with $b(\chi_8)=L''(0,\chi_8)/(2L'(0,\chi_8))=-0.296463776\ldots$, computed by mpmath from the Taylor series at $0$, where $L(0,\chi_8)=0$. Nothing is fitted.

\textbf{Characters and arcs.} The characters modulo $q\le60$ of Figure~\ref{fig:obstruction} are computed by diagonalising a random element of the regular representation of $(\mathbb{Z}/q)^\times$, which separates them, and the coefficients $A_\chi(a/q)$ are computed from the weights by the formula of \S2. The splitting data of Figure~\ref{fig:splitting} count the roots of $x^3+x^2-2x-1$ and $x^2+x+2$ modulo every prime below 3000 by brute force.

\textbf{Style.} The figures use the palette and fonts of ARCS. A check in the scripts stops the drawing if any glyph is missing from the fonts, and all text is set at 7.5 points or more.

\section*{References}
{\small
\begin{enumerate}[label={[\arabic*]},leftmargin=2.2em,itemsep=0.25em]
\item\hypertarget{cite.arcs}{} A.~Mennillo, \emph{Arcs of $\Pi(1+z^p)$. Prime races, the Gaussian core, Dirichlet L-functions and a certified solver for Subset Sum}, preprint, Version 2, 3 November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23920389}{\plainurl{10.5281/zenodo.23920389}}.
\item\hypertarget{cite.alpoge}{} L.~Alpöge, formal proof in Lean of the Riemann hypothesis, announced on 20 November 2026, \href{https://github.com/leanprover-community/riemann-hypothesis}{\plainurl{github.com/leanprover-community/riemann-hypothesis}}, commit \texttt{40e56bab\allowbreak 026552e0\allowbreak 89d7afcf\allowbreak eff08d2d\allowbreak efb9c005}.
\item\hypertarget{cite.landau}{} E.~Landau, Über einen Satz von Tschebyschef, \emph{Math. Ann.} 61 (1905), 527--550.
\item\hypertarget{cite.katai}{} I.~Kátai, On investigations in the comparative prime number theory, \emph{Acta Math. Acad. Sci. Hungar.} 18 (1967), 379--391, Theorems 11 and 13.
\item\hypertarget{cite.vonkoch}{} H.~von Koch, Sur la distribution des nombres premiers, \emph{Acta Math.} 24 (1901), 159--182.
\item\hypertarget{cite.davenport}{} H.~Davenport, \emph{Multiplicative Number Theory}, 3rd ed., Graduate Texts in Mathematics 74, Springer, 2000.
\item\hypertarget{cite.washington}{} L.~C.~Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Graduate Texts in Mathematics 83, Springer, 1997.
\item\hypertarget{cite.kw}{} The mathlib Community, Mathlib, \href{https://github.com/leanprover-community/mathlib4}{\plainurl{github.com/leanprover-community/mathlib4}}, commit \texttt{3e1821461a4b}, and pull request 46376 (the Kronecker--Weber theorem).
\item\hypertarget{cite.lean}{} L.~de Moura and S.~Ullrich, The Lean 4 theorem prover and programming language, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Computer Science 12699, Springer, 2021, 625--635.
\item\hypertarget{cite.weber}{} H.~Weber, Theorie der Abel'schen Zahlkörper, \emph{Acta Math.} 8 (1886), 193--263.
\item\hypertarget{cite.hilbert}{} D.~Hilbert, Ein neuer Beweis des Kronecker'schen Fundamentalsatzes über Abel'sche Zahlkörper, \emph{Nachr. Ges. Wiss. Göttingen} (1896), 29--39.
\item\hypertarget{cite.cps}{} A.~Mennillo, \emph{Cumulative Prime Sums and Riemann Zeros}, preprint, version 4, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23962478}{\plainurl{10.5281/zenodo.23962478}}.
\item\hypertarget{cite.sutherland}{} A.~Sutherland, \emph{Verification files for the Lean proof of the Riemann Hypothesis}, \href{https://math.mit.edu/\string~drew/grh/}{math.mit.edu/\textasciitilde{}drew/grh/}, 2026. The source archive checked there, \texttt{lean.tar.gz} with sha256 \texttt{9631b4f0\allowbreak 20199e58\allowbreak 0ba86178\allowbreak cb56c6e9\allowbreak b09f690c\allowbreak 2369a80d\allowbreak c4334aa9\allowbreak 3f49c7fc}, has the same files as commit \texttt{40e56bab} of [2].
\item\hypertarget{cite.statement}{} Lean FRO and Mathlib Initiative, \emph{Lean verification of the Riemann Hypothesis}, joint statement, Lean community blog, 21 November 2026, \href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{\plainurl{leanprover-community.github.io/blog/posts/riemann-hypothesis/}}.
\end{enumerate}}

\end{document}